\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,geometry,xcolor,fancyhdr,microtype}
\usepackage{hyperref}
\definecolor{ink}{HTML}{142F42}
\definecolor{accent}{HTML}{14645C}
\definecolor{soft}{HTML}{4A606C}
\hypersetup{colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent,
pdftitle={Counting power-free words on lines and circles},
pdfauthor={Qizheng Duan}}
\fancypagestyle{first}{\fancyhf{}
\fancyfoot[L]{\footnotesize\sffamily\color{soft}Research preprint \quad 1 January 2027}
\fancyfoot[R]{\small\bfseries\sffamily\color{ink}\thepage}}
\newtheoremstyle{pfplain}{8pt}{6pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{0.5em}{}
\theoremstyle{pfplain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\rev}[1]{\overleftarrow{#1}}
\newcommand{\cat}{\mathcal A}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}

\newcommand{\one}{\mathbf{1}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\rd}{\mathrm d}

\newcommand{\subhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\extref}[2]{\href{#1}{#2}}
\newcommand{\CaseRange}{\(q\ge3\) and \(r\ge2\), or \(q=2\) and \(r>7/3\)}
\title{Counting power-free words on lines and circles}
\author{Qizheng Duan}
\date{1 January 2027}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\color{ink}\bfseries Qizheng Duan}\hfill
{\sffamily\footnotesize\href{https://orcid.org/0009-0000-9292-3790}{ORCID 0009-0000-9292-3790}}\par
\vspace{1pt}\noindent{\sffamily\footnotesize
School of Future Technology, University of Science and Technology of China\\
\href{mailto:duanqizheng@mail.ustc.edu.cn}{duanqizheng@mail.ustc.edu.cn}}\par
\vspace{8pt}
\noindent{\sffamily\bfseries\small\color{accent}COMBINATORICS ON WORDS\quad / \quad RESEARCH MANUSCRIPT}
\par\vspace{6pt}
\noindent{\color{ink}\rule{\linewidth}{1pt}}
\par\vspace{5pt}
\noindent{\sffamily\bfseries\fontsize{26}{30}\selectfont\color{ink}
Counting power-free words\\[3pt]on lines and circles\par}
\vspace{8pt}
\noindent{\sffamily\color{soft}Computer-assisted proof \enspace$\cdot$\enspace Unrefereed}
\par\vspace{10pt}
\begingroup\small\noindent\textbf{Abstract.}
For a fixed alphabet of size \(q\), let \(A(n)\) count the length-\(n\) words
avoiding powers of exponent at least \(r\), and let \(C(n)\) count those
words all of whose rotations do so. We give a proof that
\[
                 A(n)=\lambda^n\bigl(\kappa+O(\ee^{-cn})\bigr),
       \qquad   C(n)=\lambda^n\bigl(1+O(\ee^{-cn})\bigr)
\]
for \CaseRange, with \(\lambda>1,\ \kappa\ge1,\ c>0\). The argument also
works for strict exponent cutoffs. This gives the linear asymptotic
conjectured by Noonan and Zeilberger for ternary square-free words and
answers Shur's question on circular growth. A finite test first bounds
the loss in joining two long words. We then cancel signed cuts through
long cores and use a simple pole to separate two arbitrarily long end
blocks. Comparing the two ends of one word with ends of independent
words determines the circular prefactor. We also derive uniqueness
and exponential absolute regularity of the measure of maximal entropy,
and a local analytic perturbation theorem for pattern counts.
\par\endgroup
\vspace{6pt}
\section{The counting problem}\label{sec:problem}

Let \(\cat\) be an alphabet of size \(q\). A word has period \(p\)
when symbols at distance \(p\) agree wherever both are present. A
factor means a contiguous subword. To exclude exponents at least \(r\)
we forbid, for every \(p\ge1\), each word of length
\(k_p=\lceil rp\rceil\) with period \(p\). To exclude exponents strictly
greater than \(r\), we take \(k_p=\lfloor rp\rfloor+1\) instead. A
\emph{good} word contains none of the forbidden factors. The proof
below permits any strictly increasing sequence of integers \(k_p\ge2p\)
satisfying a finite-block criterion.

Write \(X_n\) for the set of good length-\(n\) words,
\(A(n)=|X_n|\) and \(A(0)=1\). Let \(C(n)\) count words in \(X_n\)
whose rotations all belong to \(X_n\). This is a circular condition with
a specified origin and orientation. Equivalently, only factors of
length at most \(n\) on the circle are tested. Letters keep their names.
In the square-free case \(k_p=2p\), the word \(01201\) is good on the
line, but its last two and first two letters form \(0101\) on the circle.

\begin{theorem}[Linear and circular counts]\label{thm:main}
Suppose \CaseRange. For either cutoff convention the growth rate
\(\lambda=\lim_{n\to\infty}A(n)^{1/n}\) is greater than one.
There are constants \(\kappa\ge1\) and \(c>0\) such that
\begin{equation}\label{eq:main}
 \lambda^{-n}A(n)=\kappa+O(\ee^{-cn}),
 \qquad \lambda^{-n}C(n)=1+O(\ee^{-cn}).
\end{equation}
For fixed \(q\) the error bounds can be chosen uniformly in the
indicated range of \(r\). Both \(\lambda\) and \(\kappa\) may depend on
the forbidden language. The same assertions include the binary endpoint \(r=7/3\) for the strict convention.
\end{theorem}

The probability that independent uniform good words of lengths \(m,n\)
can be concatenated, and the probability that a uniform good word can
be closed into a circle, therefore satisfy
\begin{align}
 \frac{A(m+n)}{A(m)A(n)}
     &=\kappa^{-1}+O\bigl(\ee^{-c\min(m,n)}\bigr),&
 \frac{C(n)}{A(n)}
     &=\kappa^{-1}+O(\ee^{-cn}).\label{eq:probabilities}
\end{align}
For square-free words the count up to rotation is exactly \(C(n)/n\),
since a nonidentity stabilizer would make the word a proper power.
For higher exponents the same leading term \(\lambda^n/n\) holds
with an exponentially small relative error. Indeed, a word fixed
by rotation by \(j\) positions is determined by its first
\(\gcd(j,n)\) letters, and for \(0<j<n\) this is at most \(n/2\).
Hence the number of fixed words is at most
\(A(\gcd(j,n))=O(\lambda^{n/2})\), by the linear estimate.
Averaging the fixed-point counts gives the assertion.

\subhead{Questions in the literature}
Noonan and Zeilberger explicitly conjectured the first equivalent
\(A(n)\sim\kappa\lambda^n\) for ternary square-free words
\cite[p.~16 of the preprint]{NZ}. Earlier numerical work had
suggested a constant correction to \(\log A(n)-n\log\lambda\)
\cite[Eq.~(3.6)]{BEG}. Shur asked if circular and linear growth rates
coincide in the ternary case \cite[Sec.~3]{Shur}. Bui and Rosenfeld
proved a positive proportion result for square-free languages on at
least five letters and highlighted the gap at three and four letters
\cite[Cor.~4.2]{BR}. Their Problem~4.6 (Problem~1 in the preprint) asks when the two limits
in \eqref{eq:probabilities}, with \(m=n\), agree. Our result gives
this agreement for the stated exponents and alphabet sizes. It does
not characterize arbitrary forbidden sets.

\subhead{Why the two constants differ}
One cannot simply replace the language by a finite-memory
approximation and invoke a matrix eigenvalue theorem. Its growth
rate can differ from the desired one, and good finite words need
not extend in both directions. We first retain the exact language
in the interior and allow short-memory conditions at two ends.
Weighted counting gives a dimension-independent spectral estimate.
A second argument cancels all possible cuts except where very long
forbidden factors cross them. The resulting analytic matrix has a
single simple pole. Its residue gives asymptotic independence of two
ends even when their lengths grow. A circular closure then has the
same cost as one join of independent words, which fixes the
constant in the circular count.
\section{A finite-block criterion}\label{sec:criterion}

Fix integers \(0\le Q\le S\) and \(t\ge0\). Call a word
\emph{admissible} if it avoids the forbidden factors with \(p\le Q\).
For admissible \(Y,V\) let
\begin{align*}
 f_j(Y)&=\#\{x\in\cat^j:Yx\text{ is admissible}\},\\
 g(Y,V)&=\#\{x\in\cat^t:YxV\text{ is admissible}\}.
\end{align*}
Use \(F=f_t(\varnothing)\), \(a(Y)=f_t(Y)\) and
\(b(Y)=f_t(\rev Y)\), where the arrow denotes reversal.
Assume \(F>0\) and suppose there are numbers
\(0<\ell\le1\le h\), \(0\le\alpha\le D\), \(\beta>1\) with
\begin{align}
 \alpha a(Y)&\le f_{t+1}(Y)\le D a(Y),\label{eq:step}\\
 \ell\,a(Y)b(V)&\le F g(Y,V)\le h\,a(Y)b(V).\label{eq:local}
\end{align}
The inequalities include empty words and zero extension counts.
Summing the upper bound in \eqref{eq:step} over all admissible
continuations of length \(j\), then iterating, gives
\(f_{t+j}(Y)\le D^j a(Y)\).

Let \(\mathcal Z_p\) be the words of length \(k_p\) and period \(p\)
containing no forbidden proper factor. We call these minimal forbidden
words. For \(p>Q\) they are admissible, since the lengths \(k_p\)
increase strictly. Let \(B\ge0\) be an upper bound on both \(a(Z)\)
and \(b(Z)\) for all \(Z\in\mathcal Z_p,\ p>S\). We can always take
\(B=F\). Define
\begin{align}
 \gamma_p&=
 \begin{cases}
 \displaystyle\frac{h}{F}\beta^{1-t-k_p}
       \sum_{Z\in\mathcal Z_p}a(Z)b(Z),& Q<p\le S,\\[4pt]
 \displaystyle B\beta^{1-t+p-k_p},&p>S,
 \end{cases}\label{eq:gamma}\\
 \Gamma&=\sum_{p>Q}\gamma_p,\qquad
 U=\sum_{j=0}^{t-1}(D/\beta)^j,\qquad
 \Delta=\frac h\beta\sum_{p>Q}(k_p-1+U)\gamma_p.\label{eq:loss}
\end{align}
The sum defining \(U\) is zero for \(t=0\). The two numerical
requirements are
\begin{equation}\label{eq:test}
        \alpha-\Gamma\ge\beta,\qquad
        b_*:=\ell-\Delta>h/2 .
\end{equation}

\begin{theorem}[Criterion]\label{thm:crit}
Suppose \(k_p\ge2p\) are strictly increasing integers.
Conditions \eqref{eq:step}, \eqref{eq:local} and \eqref{eq:test}
imply \eqref{eq:main} with \(\lambda\ge\beta\).
\end{theorem}

We prove this criterion in Sections~\ref{sec:criterion}--\ref{sec:ends}
and verify it for the languages in Theorem~\ref{thm:main} in
Section~\ref{sec:cert}. The special choice \(Q=S=t=0\) is useful.
Then every word is admissible, \(F=B=\ell=h=1\), and
\(\alpha=D=q\).

\subsection{Two free ends}

For \(n\ge t\), let \(K(n)\) count admissible words whose middle
after removing \(t\) letters at each end is good. The middle is empty
when \(n\le2t\). In particular \(K(n)\ge A(n)\).
The following one-sided estimate is useful. For \(d\ge t\) and
admissible \(Z\), the number of words \(W\) of length \(d\) with
\(WZ\) admissible and with \(W\) good after removing its first \(t\)
letters is at most
\begin{equation}\label{eq:oneside}
                  \frac hF b(Z)K(d).
\end{equation}
Indeed, remove the last \(t\) letters of \(W\), leaving \(Y\).
Relax the condition to \(Y\) being admissible and good after its
first \(t\) letters. Sum the upper bound for \(g(Y,Z)\) over these
\(Y\). The sum of \(a(Y)\) is exactly \(K(d)\). This argument also
works for \(t\le d<2t\). Reversing words gives the corresponding
bound \(h a(Z)K(d)/F\) to the right of \(Z\).

\begin{lemma}\label{lem:growth}
For every \(n\ge t\) we have \(K(n+1)\ge\beta K(n)\).
Consequently \(\lambda=\lim A(n)^{1/n}\ge\beta\) and
\(K(n)^{1/n}\to\lambda\).
\end{lemma}
\begin{proof}
Induct on \(n\). Take an admissible \(Y\) of length \(n-t\),
good after its first \(t\) letters, and try all admissible extensions
by \(t+1\) letters. Summing \eqref{eq:step} gives at least
\(\alpha K(n)\) candidates. When \(n<2t\) there is nothing to remove.
Otherwise the new middle can fail only at its last letter, the first
letter of the extension. Choose the shortest forbidden factor \(Z\)
ending there and contained in this middle. It is minimal, since an
earlier ending was impossible. Its period parameter satisfies \(p>Q\).

If \(p\le S\), the part before \(Z\) has length
\(d=n+1-t-k_p\ge t\) and is counted by \eqref{eq:oneside}.
After \(Z\) there are at most \(a(Z)\) choices. The earlier steps of
the induction give \(K(d)\le\beta^{d-n}K(n)\). Summing over \(Z\)
costs at most \(\gamma_pK(n)\).

If \(p>S\), set aside the final \(t\) letters and retain only the
first \(p\) letters of \(Z\). Once \(p\) is given the rest of \(Z\)
is determined. The retained prefix is counted by \(K(n+1-t-k_p+p)\),
and the final \(t\) letters have at most \(B\) choices. Again the
cost is at most \(\gamma_pK(n)\). Only indices from \(t\) to \(n\)
occur. Subtracting proves the induction by \eqref{eq:test}.

Finally \(K(n+2t)\le F^2 A(n)\). This implies positivity and
exponential growth. Submultiplicativity of \(A\) gives
\(\lambda=\inf_{n\ge1}A(n)^{1/n}\). Comparing the three counts
proves the remaining assertions.
\end{proof}

\subsection{A long join}

For a large integer \(d\) write
\[
 P=d+t,\qquad M=d+2t,\qquad N=d+t,\qquad Z_d=K(M).
\]
It suffices here that \(d\ge1\) and \(d\ge k_Q\) if \(Q>0\).
For \(u,v\in X_d\) let \(T(u,v)\) count \(t\)-letter words \(x\)
for which \(uxv\) is good. No forbidden factor with \(p\le Q\)
can meet both sides of a core of length \(d\). Thus
\begin{equation}\label{eq:double}
 Z_d=\sum_{u\in X_d} a(u)b(u),\qquad
 K(2P+t)=\sum_{u,v\in X_d} b(u)a(v)T(u,v).
\end{equation}
The factors \(b(u)\) and \(a(v)\) in the second identity represent
free outer blocks of \(t\) letters on the left and right. Replacing
\(T\) by \(g\) in the second sum gives at least \(\ell Z_d^2/F\).

\begin{lemma}\label{lem:join}
The cost of this replacement satisfies
\[
 \frac F{Z_d^2}\sum_{u,v\in X_d} b(u)a(v)\bigl(g(u,v)-T(u,v)\bigr)
 \le\Delta .
\]
\end{lemma}
\begin{proof}
Consider an admissible word with the five successive parts
\[
 \underbrace{\text{left block}\ \ u\ \ x}_{M}
 \ \big|\ 
 \underbrace{v\ \ \text{right block}}_{N}.
\]
The two outer blocks and the bridge \(x\) each have length \(t\).
We count words with \(uxv\) bad. For the estimates below use
\(K(M-i)\le\beta^{-i}Z_d\) and \(K(N-i)\le\beta^{-t-i}Z_d\)
whenever the corresponding length is at least \(t\).

\subhead{A first failure in the bridge}
Suppose \(ux\) is bad. At the first completion of a forbidden
factor choose the shortest one \(Z\). It lies in \(\mathcal Z_p\)
for some \(p>Q\). Let \(z\) be the remaining \(j<t\) letters of \(x\).

If \(p\le S\), the left part before \(Zz\) has at most
\(h b(Z)K(M-k_p-j)/F\) possibilities by \eqref{eq:oneside}.
For fixed \(Zz\), the right part has at most
\(h a(Zz)K(N)/F\) possibilities. Sum over \(z\) using
\(\sum_z a(Zz)=f_{t+j}(Z)\le D^j a(Z)\), where only admissible
\(Zz\) are used.

If \(p>S\), keep the left prefix through the first \(p\) letters
of \(Z\), with at most \(K(M-k_p+p-j)\) choices. It determines
all of \(Z\). Summing the right bound over \(z\) now gives at most
\(hD^j B K(N)/F\). In both cases, after multiplication by \(F/Z_d^2\)
the contribution for this \(p,j\) is bounded by
\[
                   \frac h\beta\,\gamma_p (D/\beta)^j .
\]

\subhead{A failure across the cut}
Now \(ux\) is good. Choose a shortest forbidden factor across
the displayed cut. Both sides inside \(uxv\) are good, so it is
minimal. Say \(Z\) uses \(i\) letters on the left and \(k_p-i\)
on the right, with \(1\le i<k_p\).

If \(p\le S\), the numbers of choices for the two remainders
are bounded respectively by
\[
          \frac hF b(Z)K(M-i),\qquad
          \frac hF a(Z)K(N-k_p+i).
\]
Both bounds use the \emph{whole} word \(Z\). The whole original
word was admissible, so each remainder is admissible next to all of
\(Z\), regardless of the cut position.

If \(p>S\) and \(i\ge p\), retain the first \(p\) letters of \(Z\)
on the left. The left prefix has at most \(K(M-i+p)\) choices
and determines \(Z\). The right remainder has at most
\(h B K(N-k_p+i)/F\) choices. For \(i<p\) we have \(k_p-i\ge p\).
Keep the last \(p\) letters on the right, giving at most
\(K(N-k_p+i+p)\) choices and determining \(Z\). The left
remainder has at most \(h B K(M-i)/F\) choices.
The two outer blocks remain untouched throughout.
The normalized cost for each cut is at most \(h\gamma_p/\beta\).
Adding both cases gives \eqref{eq:loss}.
\end{proof}

\subsection{A dimension-independent spectral bound}

Write \(H(P)=K(P+t)/F\) and \(\tau_P=\lambda^{-P}H(P)\).
By Lemma~\ref{lem:join} and \eqref{eq:double},
\(H(2P)\ge b_* H(P)^2\). Iterating at \(P,2P,4P,\ldots\) and
using \(H(j)^{1/j}\to\lambda\) yields \(\tau_P\le1/b_*\).
Since \(A(n)\le K(n)\) for \(n\ge t\), there is a finite \(C_0\ge1\)
such that
\begin{equation}\label{eq:coarse}
             \lambda^n\le A(n)\le C_0\lambda^n\quad(n\ge0).
\end{equation}

Use ordinary Euclidean spaces and let \(B_d=\lambda^{-P}T\).
Its spectral radius \(\xi_d\) is at least one. Indeed, checking only
adjacent core--bridge--core windows gives
\[
       \one^\top B_d^m\one\ge\lambda^{-mP}A(mP+d)\ge\lambda^d
\]
for all \(m\). Order the cores by \(b=0<a\), \(ab>0\), \(a=0\).
Rows with \(a=0\) and columns with \(b=0\) vanish. The resulting
matrix is block upper triangular with zero first and last diagonal
blocks. On the middle block form \(V=J^{-1}(B_d)_{\rm mid}J\)
where \(J=\operatorname{diag}\sqrt{a(u)/b(u)}\).
Both \(J,J^{-1}\) have norm at most \(\sqrt F\). The squared
Hilbert--Schmidt norm, i.e. the sum of squares of matrix entries,
satisfies
\begin{align}
 \norm{V}_{\HS}^2
 &=\lambda^{-2P}\!
     \sum_{u,v\ {\rm in\ the\ middle}}
           T(u,v)^2\frac{b(u)a(v)}{a(u)b(v)}\notag\\
 &\le\frac{h\lambda^{-2P}}{F}\sum_{u,v}b(u)a(v)T(u,v)
       =h\tau_{2P}\le h/b_*<2. \label{eq:hs}
\end{align}
Here \(T(u,v)\le g(u,v)\) and we used \eqref{eq:local}.

By nonnegativity there is a unit eigenvector of \(V\) with eigenvalue
\(\xi_d\). In an orthonormal basis starting with this vector, \(V\)
is block upper triangular with first entry \(\xi_d\). The remaining
compression has operator norm at most its Hilbert--Schmidt norm,
which by \eqref{eq:hs} is at most
\(\theta=\sqrt{h/b_*-1}<1\). Fix \(r_0>1\) with \(r_0\theta<1\).
Then
\begin{equation}\label{eq:spectral}
 \begin{gathered}
 \det(I-zB_d)\text{ has a single zero in } |z|<r_0,
          \text{ simple and equal to }1/\xi_d,\\
 \sup_{|z|=r_0}\norm{(I-zB_d)^{-1}}_{\op}=O(1)
                  \quad\text{uniformly in large }d.
 \end{gathered}
\end{equation}
For the inverse bound use \(|1-z\xi_d|\ge r_0-1\) and a geometric
series for the remaining compression. Block triangular inversion
also handles the zero diagonal blocks, because
\(\norm{B_d}_{\HS}\le\lambda^{-P}A(d)A(t)\le C_0^2\).
This deals with one-sided words without assuming extendability.
\section{Cancellation at internal cores}\label{sec:cuts}

Fix a sufficiently large \(d\), with \(P=d+t\) as before. We shall
eventually keep \(d\) fixed as \(n\to\infty\). Allow the two end
cores to be much longer than \(d\). This is what will make it possible
to check a circular seam to exponential accuracy.

\subsection{Signed counts}

For integers \(a,b\ge0\) and \(m\ge1\), consider a decomposition
\begin{equation}\label{eq:path}
        u_0x_1u_1x_2\cdots u_{m-1}x_m u_m
\end{equation}
with \(u_0\in X_{d+a}\), \(u_m\in X_{d+b}\), all inner cores
\(u_i\in X_d\), and each \(x_i\) of length \(t\). Its length is
\(n=mP+d+a+b\). With the end cores as row and column indices,
let \(W_m^{a,b}\) count the good words of this form multiplied by
\(\lambda^{-mP-(a+b)/2}\).

Cutting at an internal core means using the entire core as both the
last core of the preceding piece and the first core of the following
piece. For \(J\subseteq\{1,\ldots,m-1\}\), cut at the cores in \(J\)
and require only that every piece be good. Sum these counts with
sign \((-1)^{|J|}\), using the same normalization as above, to get
\(D_m^{a,b}\). In particular \(D_1^{0,0}=B_d\). The shared core at
each cut is a matrix index summed exactly once.

Write \(Y^{a,b}(z)=\sum_{m\ge1}W_m^{a,b}z^m\) and
\(D^{a,b}(z)=\sum_{m\ge1}D_m^{a,b}z^m\), and put \(D(z)=D^{0,0}(z)\).
The symbol \(D(z)\) denotes a matrix series, distinct from the
extension bound \(D\) in \eqref{eq:step}. Splitting into one, two,
three or more pieces gives the formal identity
\[
 D^{a,b}=Y^{a,b}-Y^{a,0}(I+Y^{0,0})^{-1}Y^{0,b}.
\]
The factors in the normalization multiply correctly since internal
cut cores have zero excess length. Setting first both, then one of
\(a,b\) equal to zero and substituting back gives
\begin{align}
 I+Y^{0,0}&=(I-D)^{-1},\label{eq:gen1}\\
 Y^{a,b}&=D^{a,b}+D^{a,0}(I-D)^{-1}D^{0,b}.\label{eq:gen2}
\end{align}

\subsection{Why the signed coefficients are small}

\begin{lemma}\label{lem:cancel}
There is a constant \(C_1\) independent of \(d,a,b,m\) such that
\[
 \norm{D_1^{a,b}}_{\HS}\le C_1,\qquad
 \norm{D_m^{a,b}}_{\HS}\le (C_1\lambda^{-d/48})^m\quad(m\ge2).
\]
\end{lemma}
\begin{proof}
For one bridge use \eqref{eq:coarse} on the two dimensions and
the bound \(A(t)\) on the number of bridges per entry.
For general \(m\), every individual core and bridge in a contributing
word must be good. With the endpoints fixed, there are at most
\(A(d)^{m-1}A(t)^m\) such fillings and at most \(2^{m-1}\) cut sets.
Thus each normalized entry is bounded in modulus by
\begin{equation}\label{eq:max}
                        C^m\lambda^{-d-(a+b)/2}.
\end{equation}
Throughout this proof \(C\) may increase between inequalities.

Consider a particular word. If no forbidden occurrence starts before
an internal core and ends after that core, toggling the cut there
does not change whether all pieces are good. Indeed, any occurrence
lost on splitting a piece would have to protrude on both sides of the
shared core. The two signs therefore cancel. A necessary condition
for a nonzero contribution is that \emph{every} internal core is
strictly crossed by some forbidden occurrence.

For each inner core choose one such occurrence. Among the chosen
intervals select disjoint ones greedily in order of nonincreasing
length, discarding all intervals meeting each selected one.
A selected interval of length \(l\) and those it discards are
contained in its enlargement by \(l\) on either side. The union
before selection covered all the \(m-1\) inner cores. Hence the
sum of the selected lengths is at least \((m-1)d/3\).

Keep the original core index of each selected interval as its
anchor. There are at most \(2^{m-1}\) possible anchor sets, and a
given anchor and period parameter \(p\) leave at most \(k_p\)
starting positions, even for unrestricted \(a,b\).
Delete all but the first \(p\) symbols of each selected occurrence.
Disjointness allows unique recovery after the intervals and periods
have been specified. The total number \(L\) of deleted letters obeys
\[
                    L\ge (m-1)d/6\ge md/12 .
\]
The remaining letters form at most \(3m+1\) good pieces when cut at
the old core and bridge boundaries and the deletions. Indeed there
were \(2m+1\) pieces initially, and a deletion increases their number
by at most one. For the specified intervals there are therefore at
most \(C_0^{3m+1}\lambda^{n-L}\) fillings. Reserve the factor
\(\lambda^{-L/2}\le\lambda^{-md/24}\) and sum the rest over periods
and positions at each anchor using
\[
     \sum_{p\ge1} k_p\lambda^{-(k_p-p)/2}
     \le\sum_{l\ge1}l\lambda^{-l/4}<\infty .
\]
Including cut sets, anchors and the normalization, the sum of
absolute values of all entries is bounded by
\(C^m\lambda^{d+(a+b)/2-md/24}\). Multiplication by
\eqref{eq:max} bounds the squared Hilbert--Schmidt norm as claimed.
\end{proof}

\subsection{A simple pole}

By Lemma~\ref{lem:cancel}, for all sufficiently large \(d\) the matrix
series \(D^{a,b}(z)\) are analytic on a neighborhood of
\(|z|\le r_0\), with uniformly bounded Hilbert--Schmidt norms there.
Moreover \(D(z)-zB_d\) tends to zero uniformly on this disk as
\(d\to\infty\). For \(0\le v\le1\) the matrices
\[
               I-zB_d-v(D(z)-zB_d)
\]
are invertible on \(|z|=r_0\), by \eqref{eq:spectral} and a Neumann
series. The argument principle applied to their determinants shows
that \(\det(I-D(z))\) has just one zero, counted with multiplicity,
inside the circle. Fix such a \(d\) from now on.

The sum of entries of \(W_m^{0,0}\) is
\(\lambda^{-mP}A(mP+d)\), between \(\lambda^d\) and
\(C_0\lambda^d\) by \eqref{eq:coarse}. Thus the series on the left
of \eqref{eq:gen1} converges absolutely for \(|z|<1\) and its
entry sum diverges as real \(z\) increases to 1. Multiplying the
formal identity by \(I-D\) shows that it holds on the open unit disk.
The unique zero must be \(z=1\).

By the adjugate formula,
\[
             R_d=\lim_{z\to1}(1-z)(I-D(z))^{-1}
\]
has rank one. In fact a corank of at least two would make all
cofactors and the derivative of the determinant vanish. Put
\[
               L^{a,b}=D^{a,0}(1)R_dD^{0,b}(1).
\]
Subtract \(L^{a,b}/(1-z)\) from \eqref{eq:gen2}. The result is
analytic on the closed disk, with Hilbert--Schmidt norms on its
boundary bounded independently of \(a,b\). Cauchy's estimate gives
\begin{equation}\label{eq:rank}
      \norm{W_m^{a,b}-L^{a,b}}_{\HS}\le C r_0^{-m}\qquad(m\ge1).
\end{equation}
The same middle factor \(R_d\) occurs for every pair of endpoint
lengths. This fact removes any possible dependence on residue classes.
\section{Two ends and a circle}\label{sec:ends}

Write \(\norm{\cdot}_{\mathrm{sum}}\) for the sum of absolute
values of matrix entries. It is convenient to work first with
counts divided by \(\lambda^n\), before converting them to probabilities.

\subsection{Eliminating periodic amplitudes}

For \(n=mP+d+a+b\) let
\[
  M_m^{a,b}=\lambda^{-d-(a+b)/2}W_m^{a,b},\qquad
  M_\infty^{a,b}=\lambda^{-d-(a+b)/2}L^{a,b}.
\]
These are the normalized endpoint count and its proposed limit.
Cauchy--Schwarz costs at most
\(\sqrt{A(d+a)A(d+b)}\le C_0\lambda^{d+(a+b)/2}\).
Consequently \eqref{eq:rank} gives
\begin{equation}\label{eq:sum}
        \norm{M_m^{a,b}-M_\infty^{a,b}}_{\mathrm{sum}}
             \le C r_0^{-m}
             \quad\text{for all }a,b\ge0 .
\end{equation}
The sum of the entries of \(M_m^{a,b}\) is \(x_n=A(n)\lambda^{-n}\).
For fixed \(a,b\) the limit matrix is nonnegative. Since
\(R_d\) has rank one, the formula for \(L^{a,b}\) factors the limit
matrix as \(v_a w_b^\top\) with one vector for each end.

Write \(t_j=\lim_{m\to\infty}x_{mP+d+j}\) for \(0\le j<P\), and
read these subscripts modulo \(P\). The limits exist by
\eqref{eq:sum} and are at least one. The entry sum of \(v_a w_b^\top\)
is \(t_{a+b}\). This gives \(t_0t_{a+b}=t_at_b\).
The ratios \(t_j/t_0\) form a homomorphism from a finite cyclic
group to the positive reals under multiplication, hence are all one.
Denote the common value by \(\kappa\). Taking \(b=0,\ 0\le a<P\)
in \eqref{eq:sum} proves the first assertion in \eqref{eq:main}.

\begin{proposition}[Separation of ends]\label{prop:ends}
Let \(U_n\) be the uniform distribution on \(X_n\).
There are consistent prefix and suffix laws \(\mathsf R_k\) and
\(\mathsf L_l\), with letters written in their original order, such
that for \(k,g,l\ge0,\ n=k+g+l\),
\begin{equation}\label{eq:ends}
 d_{\TV}\bigl(\mathcal L_{U_n}(\text{first }k,\text{ last }l),
         \mathsf R_k\otimes\mathsf L_l\bigr)\le C\ee^{-cg}.
\end{equation}
The constants are independent of the window lengths.
\end{proposition}
\begin{proof}
For \(k=d+a,\ l=d+b,\ g=mP-d\), the limiting probability matrix
is \(v_a w_b^\top/\kappa\). Since its mass is one for all \(a,b\),
its first marginal depends only on \(a\) and its second only on \(b\).
The error in total variation is \(O(r_0^{-m})\) by \eqref{eq:sum}
and \(x_n\ge1\). For fixed \(k\ge d\), varying \(b\) from zero to
\(P-1\) covers all sufficiently large \(n\) and gives the same
prefix limit. The suffix argument is identical. This proves
consistency under projection and defines the laws for smaller windows.

For a general large gap enlarge both windows to length at least \(d\)
and enlarge one by fewer than \(P\) more letters to obtain a gap of
the form \(mP-d\). This changes the gap by at most \(2d+P-1\).
Projection cannot increase total variation. Increasing \(C\) covers
all smaller gaps.
\end{proof}

\subsection{The circular prefactor}

A good word fails upon closure precisely when a forbidden factor of
length at most \(n\) straddles its seam. Consider first only lengths
\(k_p\le n/5\). This condition is decided by the first and last
\(\lfloor n/5\rfloor\) letters. By \eqref{eq:ends}, its probability
differs by \(O(\ee^{-cn})\) from the probability of the corresponding
condition at the join of two independent uniform good length-\(n\)
words. We use the suffix of the first word and the prefix of the
second there.

The longer forbidden factors have exponentially small cost in both
models. Fix \(p\) and a cut using \(i\) letters on the left.
If \(i\ge p\), keep the first \(p\) letters of the occurrence and
delete its other \(k_p-p\) letters. If \(i<p\), keep the last
\(p\) letters instead. The retained period is consecutive and
determines all deleted letters, even when \(p\) does not divide \(k_p\).
On closing one word the remainder is a good contiguous word of
length \(n-k_p+p\). On joining two words the remainders are two
good words of specified lengths totaling \(2n-k_p+p\).
Using \eqref{eq:coarse}, the probability of a long obstruction
in either model is at most
\begin{equation}\label{eq:seamtail}
 C_0^2\sum_{k_p>n/5}(k_p-1)\lambda^{-(k_p-p)}=O(\ee^{-cn}).
\end{equation}
Only cuts fitting the model are counted. Thus
\[
       \frac{C(n)}{A(n)}
        =\frac{A(2n)}{A(n)^2}+O(\ee^{-cn})
        =\frac1\kappa+O(\ee^{-cn}).
\]
This proves the second assertion of \eqref{eq:main} and completes
the proof of Theorem~\ref{thm:crit}.

\subhead{Uniformity}
For fixed \(q\), suppose finitely many choices of the local data
suffice, with a common positive margin in the second inequality
of \eqref{eq:test}, a common lower bound \(\beta>1\), and bounded
short forbidden lengths. We can choose \(C_0\) in \eqref{eq:coarse}
uniformly by the doubling argument, using \(q^n\) at the finitely
many smaller lengths. All bounds in \eqref{eq:spectral} and
Lemma~\ref{lem:cancel} are then uniform. Thus a common \(d,r_0\)
works, with a uniform boundary inverse bound. The residue is bounded
by integrating the inverse on the boundary. Equations
\eqref{eq:rank}--\eqref{eq:seamtail} now give common error bounds.
This also applies when \(Q=0\), for which no short forbidden length
has to be bounded.
\section{Verification of the criterion}\label{sec:cert}

All terminating decimals in parameter choices and inequalities are
exact rationals. Here we specify the finite checks independently of
the code. The conventions for thresholds are given in
Section~\ref{sec:problem}.

\subsection{Ranges requiring no enumeration}

Take \(Q=S=t=0\). Let \(u\ge2\) and \(v\) be integers such that
\(k_p\ge up+v\) for all \(p\). Put
\(z=\beta^{1-u}\). If \((\beta-1)(u+v-1)\ge1\), the function
\((k-1)\beta^{-k}\) is nonincreasing for integral \(k\ge u+v\).
Summing two geometric series gives
\[
 \Gamma\le G=\frac{\beta^{2-u-v}}{1-z},\qquad
 \Delta\le\frac G\beta\left(u+v-1+\frac{uz}{1-z}\right).
\]
The following rows have \(q-G\ge\beta\) and \(\Delta<1/2\).
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Alphabet & \(k_p\) at least & \(\beta\) & \(G\) & Bound on \(\Delta\)\\
\midrule
\(q\ge6\) & \(2p\)   & \(9/2\) & \(9/7\) & \(22/49\)\\
\(q\ge4\) & \(2p+1\) & \(7/2\) & \(2/5\) & \(8/25\)\\
\(q\ge3\) & \(3p\)   & \(5/2\) & \(10/21\) & \(24/49\)\\
\(q\ge2\) & \(5p\)   & \(9/5\) & \(1125/5936\) & \(16793125/35236096\)\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The finite graph}\label{sec:graph}

Form the dictionary of minimal forbidden words with \(p\le Q\).
Its proper prefixes, including the empty word, form the state set.
For an admissible word use its longest suffix in that set.
Appending a letter rejects if a dictionary word is completed and
otherwise takes the longest new suffix in the state set. This works
because a newly completed minimal forbidden word with its last
letter removed is a dictionary prefix. The same is true of a new
nonempty prefix state with its last letter removed. Add a permanent
rejecting state.

The state of \(Y\) and the state of \(\rev V\) suffice to determine
\(g(Y,V)\). A fixed suffix can first be tested from the state on the
left. Reversing the whole test then reduces the other end, since
reversal preserves admissibility. For states \(i,j\) represented by
literal words, set
\[
 f_0(i)=1,\qquad G_0(i,j)=\one_{\{i\rev j\ \text{admissible}\}}.
\]
Both values are zero on a rejecting argument. For each fixed \(j\)
advance either column vector by
\begin{equation}\label{eq:dp}
             v_{\rm new}(i)=\sum_{c\in\cat} v(\delta(i,c)),
\end{equation}
where \(\delta\) is the state transition. This produces \(f_{s+1}\)
from \(f_s\), and \(G_{s+1}(\cdot,j)\) from \(G_s(\cdot,j)\).
In particular \(G_t(i,j)=g(i,\rev j)\). Check
\eqref{eq:step} at every state and check
\(\ell f_t(i)f_t(j)\le FG_t(i,j)\le h f_t(i)f_t(j)\).
A simultaneous permutation of letters changes none of these values.
Thus a single representative on one side suffices if all orientations
on the other side are included.

To generate a forbidden word of period \(p\), choose its first
\(p\) letters and continue periodically to length \(k_p\).
Testing the word with its first or its last letter removed detects
every forbidden proper factor. In a depth-first enumeration a prefix
already containing an obstruction of smaller period can be discarded.

\subsection{Ternary square-free words}\label{sec:ternary}

Take
\[
 \begin{gathered}
 Q=20,\quad t=58,\quad S=45,\qquad \ell=.9,\quad h=1.1,\\
 \beta=1.298,\quad \alpha=1.3019,\quad D=1.303 .
 \end{gathered}
\]
Every admissible forbidden word of period \(p>S\) has unequal last
two letters, so \(B=f_t(01)\) works by symmetry. The dictionary has
\(1\,143\) words and \(21\,604\) states before adding the rejecting
state. The empty state, a single letter and the \(3\,600\) canonical
longer states give \(3\,602\) representatives. There are
\(77\,817\,608\) pairs to check. Of these \(70\,644\,288\) have
positive product \(f_t(i)f_t(j)\). The minimum of
\[
    f_t(i)f_t(j)-10\abs{F G_t(i,j)-f_t(i)f_t(j)}
\]
over the positive products is \(69\,281\,535\,035\). The checks give
\(F=56\,204\,658,\ B=15\,885\,954\).

Reversal gives \(G_s(i,j)=G_s(j,i)\), so the ternary verifier
fixes the left state and advances the right one. A zero-length
bridge fails exactly when some dictionary word splits into nonempty
parts \(xy\), with \(x\) a suffix of the left state and \(\rev y\)
a suffix of the right state. Following links to the longest proper
state suffix on each side detects precisely these splits.
At step \(s\) each bridge count is bounded by \(f_s(\varnothing)\).
Before advancing, the verifier checks \(3f_s(\varnothing)<2^{32}\).

For \(21\le p\le45\) enumerate the minimal squares \(Z=xx\) with
\(x\) starting in \(01\). The orbit multiplier is exactly six.
There are \(102\,341\) such canonical roots. Read each \(Z\) and
its reverse in the graph and sum \(6a(Z)b(Z)\) by period. The
following entries provide checkpoints, including the factor six.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}\toprule
\(p\)&Weighted sum&\(\quad p\)&Weighted sum\\\midrule
21&1082826558964038&44&2733175745849730552\\
22&11856013657711818&45&3201296833904891862\\\bottomrule
\end{tabular}
\end{center}
For the remaining tail use
\[
 G_{\rm tail}=\sum_{p>S}B\beta^{1-t-p}
             =\frac{B\beta^{1-t-S}}{\beta-1},\qquad
 \sum_{p>S}(2p-1)\gamma_p
      =G_{\rm tail}\left(2S+1+\frac{2}{\beta-1}\right).
\]
The rational comparisons made by \texttt{ternary.cjs} give
\[
 \Gamma<.00352,\qquad
 \sum_{p>20}(2p-1)\gamma_p<.178,\qquad U<65 .
\]
In particular \(\alpha-\Gamma>1.298\) and
\(\Delta<(1.1/1.298)(.178+65\cdot.00352)<.345\).
The script prints upper bounds in units of \(10^{-12}\), labelling
\(U\) as \texttt{R}.
Thus \(b_*>.555>.55=h/2\). This subsection and the criterion suffice
for the ternary square-free assertions.

\subsection{Four short tests}

For the next table \(S=Q,\ B=F\). An interval \((a,b]\) corresponds
to forbidding exponents at least \(r\). For the strict convention
read it as \([a,b)\). The two square rows mean \(k_p=2p\) exactly.
The last column gives the lower bound used for \(p>Q\).
\begin{center}\small
\begin{tabular}{@{}cccccccccc@{}}
\toprule
\(q\)&Range&\(Q\)&\(t\)&\(\alpha\)&\(D\)&\(\beta\)&\(\ell,h\)&\(F\le\)&\(k_p\ge\)\\
\midrule
4&square&6&6&2.612&3&2.6&.8, 1.2&696&\(2p\)\\
5&square&3&3&\(56/15\)&4&\(11/3\)&.8, 1.2&80&\(2p\)\\
3&\((2,3]\)&4&6&2.6&2.75&2.5&.9, 1.1&486&\(2p+1\)\\
2&\((3,5]\)&4&11&1.79&1.93&1.77&.95, 1.1&1540&\(3p+1\)\\
\bottomrule
\end{tabular}
\end{center}
Partition intervals at all fractions of denominator at most \(Q\).
On each subinterval \((a,b]\) we have
\(k_p=\lfloor ap\rfloor+1=\lceil bp\rceil\) for \(p\le Q\).
The same vectors apply on \([a,b)\) under strict exclusion.
There are six and twelve vectors respectively in the two interval
rows. Each is checked by \eqref{eq:dp}. For the two square rows
the numbers of nonrejecting states are \(3\,485\) and \(226\).

For the tail \(k_p\ge up+v\), set \(p_0=Q+1\),
\(z=\beta^{1-u}\), \(l=up_0+v\), and let \(F_{\max}\) be the
tabulated upper bound. In each case
\((l-1+U)(\beta-1)\ge1\), so
\[
 \Gamma\le G=\frac{F_{\max}\beta^{1-t+p_0-l}}{1-z},\qquad
 \Delta\le\frac{hG}\beta\left(l-1+U+\frac{uz}{1-z}\right).
\]
In row order the pairs of strict upper bounds on \((\Gamma,\Delta)\)
are
\[
  (.01186,.127),\quad (.0453,.164),\quad
  (.034,.285),\quad (.0141,.297).
\]
They imply \eqref{eq:test}. The script \texttt{short\_tests.py}
also checks a separate binary cube-free certificate with
\(Q=S=9,\ t=32\).

\subsection{Binary exponents down to the transition}\label{sec:binary}

For the remaining binary cases use \(B=F,\ \ell=.95,\ h=1.05\).
Partition each row at all fractions of denominator at most \(Q\)
as above. In each resulting subinterval compute the minimum and
maximum of \(f_{t+1}/f_t\) over states with \(f_t>0\). Round the
minimum down and the maximum up to multiples of \(10^{-5}\), obtaining
\(\alpha,D\). Set \(\beta=\alpha-.003\).
\begin{center}\small
\begin{tabular}{@{}ccccccc@{}}
\toprule
Range & \(Q\)& \(S\)& \(t\)& Subintervals & \(\Gamma<\)& \(\Delta<\)\\
\midrule
\((7/3,5/2]\)&22&47&85&25&.002750&.384112\\
\((5/2,8/3]\)&12&23&40&8&.002725&.170852\\
\((8/3,3]\)&9&18&35&9&.002351&.113679\\
\bottomrule
\end{tabular}
\end{center}
The script \texttt{binary.cjs} verifies \eqref{eq:step},
\eqref{eq:local} and \(\beta>1\) on all 42 intervals and reports
upper bounds rounded upwards to multiples of \(10^{-9}\).
It suffices to confirm \(\Gamma<.0028\) and \(\Delta<.39\),
since \(h/2=.525\).

\subhead{Interval bounds without sampling exponents}
Fix a subinterval \((a,b]\) and put \(l_p=\lfloor ap\rfloor+1\),
\(u_p=\lceil bp\rceil\). Then \(l_p\le k_p\le u_p\).
For \(Q<p\le S\) enumerate length-\(p\) roots whose periodic
continuation through length \(l_p\) avoids every period \(j<p\)
at length \(u_j\). This is a superset of the required roots. Indeed,
any such earlier violation would contain a forbidden factor of
length \(k_j<k_p\) inside the purported minimal word.
For each \(m=l_p,\ldots,u_p\), sum \(a(Z)b(Z)\) over the retained
roots whose periodic length-\(m\) prefix \(Z\) is admissible.
Use the \emph{maximum of these sums} for the period-\(p\) weight.
Complementation permits keeping just the roots starting with zero
and multiplying by two.

We may replace \(k_p\) by \(l_p\) both in the geometric factor and
in its first moment, because
\((l_{Q+1}-1)(\beta-1)\ge1\). For \(p>S\), write \(a=u/v\)
in lowest terms. Group periods by their residue modulo \(v\).
With \(z=\beta^{-(u-v)}\) and \(p_0=S+1,\ldots,S+v\), the contribution
of \(p_0+v\mathbb Z_{\ge0}\) to \(\Gamma\) is bounded by
\(G_{p_0}=F\beta^{1-t+p_0-l_{p_0}}/(1-z)\). Its contribution to
\(\sum(k_p-1)\gamma_p\) is at most
\(G_{p_0}(l_{p_0}-1+uz/(1-z))\). This follows from
\(l_{p+v}=l_p+u\).

\subhead{A reduction of the bridge checks}
The following acceleration can be omitted by implementing
\eqref{eq:dp} directly. Initially separate the reject state from
all other states. At step \(j+1\) classify states by the ordered
pair of classes of their two successors at step \(j\). Equality
at step \(j\) means accepting the same words of length exactly \(j\).
Once this partition repeats consecutively, say at depth \(e\), it
is the same for every length at least \(e\). Every case reaches this
point before \(t\). A state equivalent to rejection at that depth
has no long extension.

When the remaining bridge length \(s\) is at least \(e\), either
endpoint may be replaced by its class representative. For example,
testing the left state involves appending a word of length at least
\(s\), and the analogous statement on the right follows by reversal.
If \(s>e\) and the reversed right state has just one nondead successor,
the last bridge letter is forced. Advance this state and reduce
\(s\) by one. Both the bridge count and the original right extension
count are preserved, with the latter now evaluated at length \(s-1\).
Use the original length-\(t\) extension count on the left. The
checks use integer cross-products. Complementing both sides is a
final symmetry.

The tables exhaust the stated ranges under both conventions. There
are only finitely many local choices for each fixed alphabet, with
a strict common lower bound on the second margin in
\eqref{eq:test}. The uniformity argument in Section~\ref{sec:ends}
therefore applies. This proves Theorem~\ref{thm:main}.
\section{The binary zero-entropy range}\label{sec:zero}

The binary growth transition at \(7/3\) was established by
Karhum\"aki and Shallit \cite{KS}. Here we exploit the alignment
behind their factorization to bound extensions of a \emph{specified}
prefix. This permits highly unequal lengths in the joining question.

\begin{theorem}\label{thm:zero}
Use two letters and exclude exponents at least \(r\) for
\(2<r\le7/3\), or exponents greater than \(r\) for \(2\le r<7/3\).
Put \(s=\log_2(20/9)>1\). Then \(\lambda=1\) and
\[
 \frac{A(m+n)}{A(m)A(n)}=O(\min(m,n)^{1-s}),\qquad
 \frac{C(n)}{A(n)}=O(n^{1-s}).
\]
In particular the two limits are both zero.
\end{theorem}

Together the two theorems give equality of the two limits for
all infinite power-free languages in the range \(q\ge2,\ r\ge2\)
under both conventions. Binary square-free words have maximum
length three, and so do not furnish an infinite language here.

\subsection{Alignment and extensions}

Let \(\phi(0)=01,\ \phi(1)=10\), extended by concatenation. All
languages in Theorem~\ref{thm:zero} forbid three equal letters, a
five-letter alternating word, and \(1001001\) and its complement.
In a good word of length \(N\ge7\), mark the start of every equal
adjacent pair, numbering positions from 1. Successive marks are
at distance \(2,3\) or \(4\). There is a mark internal to the word,
at a position from 2 to \(N-2\), since otherwise its interior would
alternate. A gap of three between consecutive internal marks gives
\(00100\) or its complement, and the two neighboring letters force
the forbidden seven-letter pattern. Thus all internal marks have
the same parity.

Choose the opposite parity for starts of the two-letter blocks.
At each end delete an unpaired letter if necessary, or delete a
pair if it is aligned but equal. The result gives
\begin{equation}\label{eq:phi}
   w=a\phi(y)b,\qquad a,b\in\{\varnothing,0,1,00,11\},
\end{equation}
with \(y\) good, since the image of any forbidden factor doubles
both its length and period. The alignment and \(a\) are determined
already by any prefix of length at least seven.

Conversely \(\phi\) preserves goodness. Every forbidden factor here
has length \(L>2p\) and period \(p\). For \(p\) odd, the first
\(2p+1\) letters would give two matching groups of \(p\) adjacent
pairs. Of each two corresponding pairs, one is an aligned block
with distinct letters. The whole factor would alternate over its
first \(2p+1\) letters, contradicting odd period. If \(p=2h\),
reading every second letter from the first gives a factor of \(y\)
or its complement of length \(\lceil L/2\rceil\), period \(h\)
and at least as large an exponent. This also applies to cyclic
reading when \(L\le2|y|\).

On the circle, for \(N\ge7\) the mark gaps can only be 2 or 4.
There is a unique alignment, and the two possible positions of
the origin in its block yield
\[
   C(N)=0\ \text{for odd }N,\qquad C(N)=2C(N/2)\ \text{for even }N .
\]
For lengths one through six the counts are \(2,4,6,6,0,18\)
by checking triples and length-five alternating factors.
In particular \(C(n)\le3n\).

For a fixed good prefix \(u\) of length \(m\ge n-4\), let
\(g_u(n)\) count its good extensions by \(n\) letters. We claim
\begin{equation}\label{eq:ext}
               g_u(n)\le128(n-1)\qquad(n\ge2).
\end{equation}
For \(2\le n\le10\) use \(2^n\). Otherwise \(m\ge7\),
so \eqref{eq:phi} fixes \(a\) for all extensions. Write
\(m-|a|=2m'+\delta\), with \(\delta\in\{0,1\}\).
The \(m'\) complete blocks already read determine a fixed prefix
\(u'\) of \(y\). Its remaining length \(n'\) satisfies
\[
 n'=(n+\delta-|b|)/2,\qquad 2\le n',\quad
 n'-1\le(n-1)/2,\qquad m'-n'\ge-4 .
\]
If \(|b|\) is odd there are at most two single-letter choices.
Otherwise there are two possible lengths, zero and two. At length
two the repeated letter must differ from the last letter of
\(\phi(y)\). Thus there are at most two contributions, each bounded
by the induction hypothesis for its own \(n'\). This proves
\eqref{eq:ext}. Also \eqref{eq:phi} yields a polynomial upper
bound for \(A(n)\), by iterating
\(A(n)\le25\max_{j\le n/2} A(j)\) for \(n\ge7\).

\subsection{A lower bound using four prefix types}

It suffices to count \emph{overlap-free} words, which avoid every
factor of length \(2p+1\) of period \(p\). They are good for all
cutoffs in this section. Up to complementation their first four
letters have types
\[
     0010,\qquad 0011,\qquad 0100\text{ or }0101,\qquad 0110.
\]
Let \(x(n)\) be the column of counts by type, including both
orientations. For an overlap-free word \(z\) of length at least
four, take \(\phi(z)\) and independently keep or delete its final
letter. At the left keep the first letter, delete it, or, only
in the first input type, change it to equal its neighbor.

For the changed first letter we may suppose \(z\) starts with
\(0010\). The new prefix is \(1101100\). Any new overlap has to
start at position 1. An even period would repeat the initial
equal pair at the start of an unchanged aligned block. An odd
period \(p\ge5\) would repeat the equal pair at positions 4 and 5
at an unchanged aligned block, since \(5+p\le2p+1\).
The displayed prefix excludes periods 1 and 3 directly.

The constructions are injective jointly in the input and the
operations. The two possible alignments are distinguishable:
otherwise the suffix starting at position 2 would alternate for
at least five letters. Alignment determines whether the initial
letter was deleted. If it was retained, equality of the first two
letters detects a change. Parity then determines the final deletion.
Any deleted letter is determined by its mate.
Directly applying these operations to the four types
gives, with columns indexing inputs,
\[
 S=\begin{pmatrix}1&0&0&0\\0&0&0&0\\1&1&0&0\\0&0&1&1\end{pmatrix},
 \qquad
 U=\begin{pmatrix}0&0&0&1\\0&0&1&0\\1&1&0&0\\0&0&0&0\end{pmatrix}.
\]
Here \(S\) keeps or changes the first letter and \(U\) deletes it.
Hence, entrywise,
\[
 x(2j)\ge Sx(j)+Ux(j+1)\quad(j\ge4),\qquad
 x(2j+1)\ge(S+U)x(j+1)\quad(j\ge3).
\]
For \(v=(18,12,27,22)^\top\) we have
\((S+U)v=(40,27,60,49)^\top\ge(20/9)v\).
The four words \(001001,001100,010010,011001\) and their prefixes
supply every type for lengths 4, 5 and 6. Induction now gives
\(x(n)\ge c n^s v\) with \(c=1/(27\cdot6^s)\): each input length
on the right is at least half the output length.

It follows that \(A(n)\ge79c n^s\) for \(n\ge4\) and the growth
rate is one. For \(m\ge n\ge2\), summing \eqref{eq:ext} over all
prefixes gives \(A(m+n)\le128(n-1)A(m)\). Combining the bounds
with \(C(n)\le3n\) proves Theorem~\ref{thm:zero}, since each ratio
is at most one for the remaining small lengths.
\section{The measure of maximal entropy}\label{sec:mme}

Return to the hypotheses of Theorem~\ref{thm:crit}. Let
\(\mathcal X\subseteq\cat^{\mathbb Z}\) be the shift space of sequences
with no forbidden factor. We use natural logarithms. A finite good
word might have no two-sided extension. The next construction avoids
identifying \(X_n\) with the length-\(n\) language of \(\mathcal X\).

\begin{theorem}\label{thm:mme}
The topological entropy of \(\mathcal X\) is \(\log\lambda\).
There is a unique invariant probability measure \(\mu\) with this
entropy. Let \(J_g\) denote the joint law under \(\mu\) of the past
through coordinate 0 and the future from coordinate \(g+1\) onwards,
with the latter reindexed from 1. Write \(M=\mu^-\otimes\mu^+\)
for the product of their marginals. Then
\begin{equation}\label{eq:mix}
      d_{\TV}(J_g,M)\le C\ee^{-cg}.
\end{equation}
In particular \(\mu\) is mixing and the shift is Bernoulli with
respect to \(\mu\).
\end{theorem}

\begin{proof}
Let \(\mathsf R,\mathsf L\) be the right and left half-line laws
defined by the consistent endpoint limits of Proposition~\ref{prop:ends}.
Consider the law of a \(k\)-letter window in a uniform good word
with \(i\) letters before and \(j\) after it. Its position is fixed
in advance. By \eqref{eq:ends} this law is within \(C\ee^{-cj}\)
of the window after \(i\) letters of \(\mathsf R\), and within
\(C\ee^{-ci}\) of the window before the last \(j\) letters of
\(\mathsf L\). Comparing the two half-line distributions, first
with one index fixed and then with both large, shows they have the
same limit \(\mu_k\). More explicitly, two right-half windows at
distances \(i,i'\) from their endpoints differ by at most
\(C(\ee^{-ci}+\ee^{-ci'})\) on letting \(j\to\infty\).
The original finite-word law is thus within
\begin{equation}\label{eq:bulk}
                 C(\ee^{-ci}+\ee^{-cj})
\end{equation}
of \(\mu_k\), uniformly in \(k\). Projection on either side makes
the \(\mu_k\) consistent, giving a stationary law \(\mu\) supported
on \(\mathcal X\).

Take two finite windows separated by \(g\) letters. Pad them by
\(i,j\) letters on the outside and apply \eqref{eq:ends} to the
two enlarged ends. Project onto the windows and let \(i,j\to\infty\).
Equation \eqref{eq:bulk} gives the two marginal limits. The error is
at most \(C\ee^{-cg}\), regardless of the window lengths.
Total variation on the full pair of half-lines is the supremum
over these finite projections, by approximation by cylinder events.
This proves \eqref{eq:mix}. The coordinate partition is a finite
weak Bernoulli generator, so the assertion on isomorphism follows
from the Friedman--Ornstein theorem \cite{FO}.

The probability of a fixed \(k\)-letter window value is bounded
above by \(A(i)A(j)/A(i+k+j)\). Taking limits gives
\(\mu_k(w)\le\kappa\lambda^{-k}\).
Thus its Shannon entropy is at least \(k\log\lambda-\log\kappa\).
Every invariant measure on \(\mathcal X\) has entropy rate at most
\(\lim_n n^{-1}\log A(n)=\log\lambda\), and the same upper bound
holds for topological entropy. This proves the entropy claims.

If \(\nu\) is any other invariant law of maximal entropy, write
\(H(\nu_N)\) for its block entropy. By subadditivity,
\(H(\nu_N)\ge N\log\lambda\). Its relative entropy against the
uniform law on all good words satisfies
\[
 D_{\rm KL}(\nu_N\Vert U_N)=\log A(N)-H(\nu_N)
                         \le\log\kappa+o(1).
\]
Project to a fixed central \(k\)-window and pass to the limit.
Data processing and lower semicontinuity give
\(D_{\rm KL}(\nu_k\Vert\mu_k)\le\log\kappa\) for every \(k\).
This implies \(\nu\ll\mu\). Indeed for any cylinder event \(E\)
the binary relative entropy bound gives
\(\nu(E)\log(1/\mu(E))\le\log\kappa+\log 2\).
Events are approximable by cylinder events under \(\nu+\mu\),
so a \(\mu\)-null event has zero \(\nu\)-mass.
Since \(\mu\) is ergodic and the two-sided shift is invertible,
the invariant density is constant. Thus \(\nu=\mu\).
\end{proof}

\subsection{The cost of joining two infinite ends}

One can strengthen the absolute regularity in \eqref{eq:mix}. The
following description also identifies the limiting probability in
\eqref{eq:probabilities} without an asymptotic counting convention.
Let \(T=\mathsf L\otimes\mathsf R\). For half-lines \(l,r\) let
\(N_g(l,r)\) count the \(g\)-letter words \(z\) for which \(lzr\)
belongs to \(\mathcal X\). Then
\begin{equation}\label{eq:density}
            J_g(\rd l,\rd r)=
            \kappa\lambda^{-g}N_g(l,r)\,T(\rd l,\rd r).
\end{equation}
At \(g=0\) the density is \(\kappa\) times the indicator of a good
join. In particular independent ends sampled from the two boundary
laws have joining probability \(1/\kappa\).

To see \eqref{eq:density}, start with two independent uniform good
words of length \(n\) and sum over all intervening \(g\)-letter
words, keeping only good concatenations. Multiply this measure by
\(A(n)^2/A(2n+g)\). It is now the law of a uniform good word of
length \(2n+g\), projected off its gap. For fixed \(g\), the factor
tends to \(\kappa\lambda^{-g}\). A test restricted to finite end
windows and to forbidden lengths \(\le L\), with \(L>g\), passes
to the limit by the endpoint laws. In this test the middle word
must itself be good. For a longer obstruction crossing either seam,
fix its period and cut, retain its first \(p\) letters and delete
the rest. For each such choice the remaining letters form at most
four good pieces, since the two original words and the gap were
individually good. After division by \(A(n)^2\) the total omitted
mass is bounded by
\[
              2C_0^4\lambda^g
              \sum_{k_p>L}(k_p-1)\lambda^{-(k_p-p)} .
\]
Let \(L\to\infty\) and use \eqref{eq:bulk}. This proves
\eqref{eq:density} on cylinder events and hence on all events.

\begin{corollary}\label{cor:density}
We have \(J_g\ll M\) and
\(\norm{\rd J_g/\rd M-1}_{L^{3/2}(M)}=O(\ee^{-cg})\),
possibly with a smaller \(c>0\).
\end{corollary}
\begin{proof}
Write \(h_g=\kappa\lambda^{-g}N_g\) and let
\(f=\rd\mu^-/\rd\mathsf L,\ b=\rd\mu^+/\rd\mathsf R\).
Both exist and are bounded by \(\kappa\) by \eqref{eq:density}
at \(g=0\). The marginals imply \(h_g=0\) almost everywhere on
\(\{fb=0\}\), which proves absolute continuity.

Let \(b_g(r)=\lambda^{-g}\#\{z\in\cat^g:zr\text{ is good}\}\).
It is the density with respect to \(\mathsf R\) of the law obtained
by dropping its first \(g\) letters. Indeed, prepend every good
\(g\)-block to a uniform good \(n\)-word, keep good joins and
multiply by \(A(n)/A(n+g)\). Projection to the final \(n\) letters
gives exactly the law after dropping the first \(g\) letters of a
uniform good \((n+g)\)-word. The multiplier tends to \(\lambda^{-g}\).
Truncation at \(L>g\) and the one-seam version of the preceding
tail bound give the asserted density on finite windows. Hence
\(\int|b_g-b|\,\rd\mathsf R=O(\ee^{-cg})\) by
\eqref{eq:bulk} and finite projection. Put \(w=|h_g-fb|\).
Since \(h_g\le\kappa b_g\), one has
\(w\le\kappa(2b+|b_g-b|)\). Also
\(\int w\,\rd\mathsf L\le2b\) and \(\int w\,\rd\mathsf R\le2f\)
by the marginal identities. With ratios defined as zero where the
denominator vanishes, these bounds give
\[
 \int\frac{w}{f}\,\rd T\le2,\qquad
 \int\frac{w^2}{b}\,\rd T
 \le2\kappa\left(\int w\,\rd T+\int |b_g-b|\,\rd\mathsf R\right).
\]
The right side of the second inequality is exponentially small by
\eqref{eq:mix}. Cauchy--Schwarz applied to
\(\int w^{3/2}/\sqrt{fb}\,\rd T\) finishes the proof.
\end{proof}
\section{Local statistics}\label{sec:pressure}

Still assume Theorem~\ref{thm:crit}'s hypotheses. Let
\(f:\cat^l\to\mathbb R^j\) be fixed. For \(w\) of length \(n\) write
\(S(w)\) for the sum of \(f\) over all its linear length-\(l\)
windows, and \(S^\circ(w)\) for the sum over the \(n\) cyclic windows
when \(n\ge l\). Use the bilinear dot product for complex parameters.
Let \(A_n(s)\) be the sum of \(\exp(s\cdot S(w))\) over \(X_n\),
and \(C_n(s)\) the analogous sum using \(S^\circ\) over the words
counted by \(C(n)\).

\begin{theorem}\label{thm:pressure}
There are functions \(p(s),K_*(s)\), holomorphic in a complex
neighborhood of zero, with \(p(0)=\log\lambda,\ K_*(0)=\kappa\),
such that uniformly on a smaller closed neighborhood,
\begin{align}
 \ee^{-np(s)}A_n(s)&=K_*(s)+O(\ee^{-cn}),&
 \ee^{-np(s)}C_n(s)&=1+O(\ee^{-cn}).\label{eq:weighted}
\end{align}
In particular for a uniform good word on either the line or the
marked circle, with \(S_n=S\) or \(S^\circ\) respectively,
\[
  \frac{S_n-n\nabla p(0)}{\sqrt n}
       \ \Longrightarrow\ \mathcal N(0,\nabla^2 p(0)).
\]
For letter counts, the covariance on the subspace of coordinates
summing to zero is positive definite.
\end{theorem}

\begin{proof}
Choose \(d\ge l\) large enough for Sections~\ref{sec:cuts}
and~\ref{sec:ends}. In the definitions of \(W_m^{a,b}\) and
\(D_m^{a,b}\) weight a word \(w\) with end cores \(u,v\) by the
additional factor
\begin{equation}\label{eq:weight}
 \exp\left(s\cdot\left[S(w)-\tfrac12 S(u)-\tfrac12 S(v)\right]\right).
\end{equation}
A window cannot protrude on both sides of a shared core. Thus the
sum of the two window sums at a cut counts exactly the windows
inside that core twice. The half-end corrections in
\eqref{eq:weight} ensure that weights multiply, and the formal
identities \eqref{eq:gen1} and \eqref{eq:gen2} persist.

On \(\norm{s}\le\delta\), the bounds of Lemma~\ref{lem:cancel}
are multiplied by at most \(\exp(C\delta n)\). Indeed the weight
of a word is independent of its cuts, so the same cancellations
apply before taking absolute values. With \(d,P\) fixed, take
\(\delta>0\) small. The \(D^{a,b}(z,s)\) series converge normally
on a neighborhood of the closed \(z\)-disk of radius \(r_0\),
and have Hilbert--Schmidt norms at most \(C\exp(C\delta(a+b))\)
on this disk. The implicit function theorem and the nonvanishing
of the determinant on the boundary give one simple zero
\(\zeta(s)\) of \(\det(I-D(z,s))\) there in the interior,
with \(\zeta(0)=1\). Define
\[
 p(s)=\log\lambda-P^{-1}\log\zeta(s),\qquad
 R(s)=\lim_{z\to\zeta(s)}(1-z/\zeta(s))(I-D(z,s))^{-1}.
\]
Here the logarithm is chosen near 1. The matrix \(R(s)\) is
holomorphic of rank one. As in \eqref{eq:rank}, Cauchy's estimate
after removing the pole gives
\begin{multline}\label{eq:weighted-rank}
 \big\| W_m^{a,b}(s)-\zeta(s)^{-m}D^{a,0}(\zeta(s),s)
          R(s)D^{0,b}(\zeta(s),s)\big\|_{\HS}\\
                 \le C\exp(C\delta(a+b))r_0^{-m}.
\end{multline}

Let \(M_n(s)\) be the matrix of the full weighted endpoint counts
multiplied by \(\ee^{-np(s)}\). To restore the endpoints, multiply
entry \((u,v)\) in \eqref{eq:weighted-rank} by
\[
 \lambda^{mP+(a+b)/2}
         \exp\bigl(-np(s)+s\cdot[S(u)+S(v)]/2\bigr).
\]
In the leading term the \(m\)-dependence cancels, because
\(\lambda^{mP}\zeta(s)^{-m}=\ee^{mPp(s)}\).
Call the resulting leading matrix \(L_{a,b}(s)\).
It has a common rank-one middle factor, with left and right factors
depending only on \(a\) and \(b\) respectively. Since
\(|p(s)-\log\lambda|\le C\delta\), the dimension estimate used for
\eqref{eq:sum} now gives
\begin{equation}\label{eq:sum-weighted}
        \norm{M_n(s)-L_{a,b}(s)}_{\mathrm{sum}}
            \le C\ee^{C\delta n} r_0^{-m}.
\end{equation}
Constants multiplying \(\delta\) can be kept fixed as the
neighborhood shrinks.

For fixed \(a,b\) this error decays exponentially when \(\delta\)
is sufficiently small. The limits of the normalized totals along
residue classes therefore obey the same rank-one identities as
the \(t_j\) of Section~\ref{sec:ends}. The total in residue zero
is nonzero near \(s=0\). Each ratio to that total is a continuous
\(P\)-th root of unity equal to one at zero, so all are one.
The common value \(K_*(s)\) is holomorphic, and using bounded
\(a,b\) proves the first part of \eqref{eq:weighted}.

For the circle take \(m=\lfloor n/(2P)\rfloor\) and split
\(n-mP-d\) nearly equally between \(a,b\). The two end cores
each have length at least \(n/5\) for large \(n\).
Write \(\tau(M),r(M),c(M)\) for the total, row-sum column and
column-sum column of a matrix. For a complex matrix of rank at
most one we have \(\tau(L)L=r(L)c(L)^\top\). By
\eqref{eq:coarse} we have \(\norm{M_n}_{\mathrm{sum}}\le C\ee^{C\delta n}\).
Using this in \eqref{eq:sum-weighted} gives
\begin{equation}\label{eq:bilinear}
 \norm{\tau(M_n)M_n-r(M_n)c(M_n)^\top}_{\mathrm{sum}}
          \le C\ee^{C'\delta n}r_0^{-m}=O(\ee^{-cn})
\end{equation}
after decreasing \(\delta\) further. This estimate is valid for
complex parameters without using a probability measure.

Test the seam from \(v\) back to \(u\) for forbidden lengths at most
\(n/5\). Multiply the indicator of passing by the exponential weight
of the \(l-1\) windows over that seam. This bounded function of the
two ends restores exactly the missing windows both on closing one
word and on joining independently chosen ends of two words.
Pairing it with \eqref{eq:bilinear} and using \eqref{eq:seamtail}
for the longer factors gives
\[
 \bigl(\ee^{-np(s)}A_n(s)\bigr)\bigl(\ee^{-np(s)}C_n(s)\bigr)
     =\ee^{-2np(s)} A_{2n}(s)+O(\ee^{-cn}).
\]
Indeed the additional cost in the long-factor bound is at most
\(\ee^{C''\delta n}\), absorbed by taking \(\delta\) small.
Division by the first factor proves the second assertion of
\eqref{eq:weighted}.

The central limit statement follows by substituting
\(s=i y/\sqrt n\), expanding \(p\) to second order and taking
characteristic functions. The gradient and Hessian are real,
since the branches are real for real \(s\). For any real direction
the circular mean and variance are the first and second derivatives
of \(\log C_n\) at zero in that direction. On a smaller polydisk,
\(\ee^{-np(s)}C_n(s)\) lies within \(1/2\) of one for all sufficiently
large \(n\). Its logarithm is uniformly \(O(\ee^{-cn})\).
Cauchy's estimates give the same bound for the first two derivatives
of the error at zero. The mean and variance are therefore \(n\)
times the corresponding derivatives of \(p\), up to exponentially
small errors. In particular the Hessian is positive semidefinite.

For letter counts, the circular mean of each count is exactly
\(n/q\) by symmetry. Zero asymptotic variance for that coordinate
would force exponentially small circular variance. When \(n\equiv1
\pmod q\), every integer differs from \(n/q\) by at least \(1/q\),
a contradiction since \(C(n)>0\) eventually. By permutation symmetry
and the fixed sum, the Hessian is
\(\sigma^2(I-q^{-1}\one\one^\top)\) for some \(\sigma^2>0\).
\end{proof}
\section{Consequences, provenance and checks}\label{sec:notes}

\subsection{As the exponent varies}

For fixed \(q\ge3\), write \(\lambda_\ge(r),\kappa_\ge(r)\)
for the two constants under the exclusion of exponents at least
\(r\), and \(\lambda_>(r),\kappa_>(r)\) for strict exclusion.

\begin{corollary}\label{cor:jumps}
On \([2,\infty)\) both constants have bounded variation and are
pure jump functions. For either \(u=\lambda\) or \(u=\kappa\),
write \(J_u(x)=u_>(x)-u_\ge(x)\). For \(2\le a<b\) one has
\[
     u_\ge(b)-u_\ge(a)=
          \sum_{x\in[a,b)\cap\mathbb Q}J_u(x).
\]
The series converges absolutely. For \(x=i/j\) in lowest terms
\(\abs{J_u(x)}\le C\ee^{-ci}\). At irrational \(x\) the two
conventions agree.
\end{corollary}
\begin{proof}
Approximate the two functions by \(A(n+1)/A(n)\) and
\(A(n)^2/A(2n)\) respectively. By Theorem~\ref{thm:main} both
approximations have uniform error \(O(\ee^{-cn})\).
They are step functions with possible jumps only at fractions
of numerator at most \(2n\), since each decision involves a factor
of length at most \(2n\). With the two conventions their values
at rational thresholds are respectively the left choice and the
right choice. This includes the specified value at 2 and its
right limit. Two successive approximations differ by a step
function of total variation \(O(n^2\ee^{-cn})\), by counting the
possible breakpoints. Their telescoping series therefore converges
in total variation as well as uniformly. Each step function has
the asserted sum of jumps, so absolute convergence permits the
same identity in the limit. For the individual jump at \(i/j\),
take the last approximation with \(2n<i\), increasing the constant
for small \(i\).
\end{proof}

The corollary alone does not assert that every rational jump is
nonzero. Also, for each fixed language of Theorem~\ref{thm:main},
\eqref{eq:main} implies that the two generating functions
\[
 \sum_{n\ge0}A(n)z^n-\frac{\kappa}{1-\lambda z},
 \qquad
 \sum_{n\ge1}C(n)z^n-\frac{\lambda z}{1-\lambda z}
\]
are analytic on some disk of radius strictly greater than
\(1/\lambda\). This is a local continuation result. It makes no
assertion about a possible natural boundary on the unit circle.

\subsection{Relation to previous work}

Forbidden-word clusters and the use of finite-memory approximations
have a long history \cite{GJ,NZ,RG}. The extension estimates and
charging of a failed join to the repeated letters are related
to \cite{BR,Rosenfeld}. In particular, finite-state extension
weights obtained by iterating a truncated transition matrix occur
also in the public manuscript \cite{Lists}. Our argument requires
a two-ended weighted estimate for the exact language in the
interior, followed by dimension-independent control of the signed
cut matrices. All the needed estimates are given above.

Prior results in symbolic dynamics include sufficient conditions
for uniqueness of the measure of maximal entropy due to Pavlov
\cite{Pavlov}, uniqueness for power-free languages at exponents
greater than 12 due to Climenhaga \cite{Clim}, and a preprint of Wu
and Zhang \cite{WZ} on finiteness of ergodic maximizing measures
and a Bernoulli property up to finite period. The latter proof also
yields qualitative absolute regularity on phases. Lima and Matheus
\cite[Thm.~B]{LM} obtain exponential absolute regularity assuming
uniqueness, total ergodicity, a uniform counting bound and an
exponential gap for minimal forbidden words of the two-sided
language. Here uniqueness and mixing follow from the same finite
test as the asymptotics. Our counts and minimal forbidden words
are defined for all locally allowed finite words.
We make no assertion of full support on the two-sided shift.
The local analytic assertion of Section~\ref{sec:pressure} addresses
the neighborhood of unit letter weights in the setting studied in
\cite{RG,GH}. It does not settle global analyticity for arbitrarily
large weights.

\subsection{Reproduction and status}

In the \texttt{anc/} directory of the Hexagon source, run
\texttt{python3 -ISB verify.py} with Python 3.10 or newer.
This rebuilds the finite inputs using only the Python standard library.
The option \texttt{--ternary-only} selects just Section~\ref{sec:ternary}.
A second implementation is in the
\href{https://github.com/DamienHarry/square-free-seams/blob/v1.0.0/main-proof.zip}{original verification kit}
(Python 3.10+ and Node.js 20+). Large weighted sums, geometric tails
and critical comparisons use integer or rational arithmetic.
The implementations check range bounds before relying on fixed-width
counts. The binary interval verifier includes an independent
recomputation of the endpoint weights and a check against the
42-row transcript. No numerical fit is used in the proofs.

Internal checks included separate derivations of key counting
and analytic steps and alternative implementations of the finite
checks. The manuscript has not
been externally refereed or formally verified in a proof assistant.
The search for prior work is necessarily incomplete.
\par\medskip\noindent{\sffamily\bfseries\color{ink}Research materials and disclosure.}
The \href{https://github.com/DamienHarry/square-free-seams/tree/v1.0.0}{accompanying repository} provides the finite certificates, alternative implementations and quantitative supplements. The analytic arguments require separate review.
OpenAI GPT-6.3 Astra assisted with a small portion of the mathematical
derivations. OpenAI Codex assisted with reference checks, preparing the
manuscript for distribution, adapting the verification scripts for this
archive and rerunning the finite checks.

\begingroup
\fontsize{9.5}{10.8}\selectfont

\endgroup
\end{document}